\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Unit congruences in a procyclic field},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Unit congruences in a procyclic field}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct one computable procyclic field in which
unit congruences distinguish every two subfields.
A prime modulus and the fixed residue five suffice.
In each subfield the decision problem has exactly the
truth-table degree of the set of prime degrees that occur.
We prove the converse reduction by determining the simultaneous
rational residues of units at split prime powers.
The local degrees can grow arbitrarily slowly, and bounded
height sets remain effectively computable after every finite
extension.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Given an algebraic number, one may be able to decide whether
it lies in a field without being able to decide whether that
field has a subfield of a specified degree. We show that a
single family of conics measures this distinction. Even the
input primes used for the lower reduction may split completely.

Davis, Putnam, Robinson and Matiyasevich \cite{DPR,Mat}
established the connection between computable enumeration
and Diophantine representation. Sun and Xie \cite{SX} study
the number of ordinary integer variables. Here we change
the coefficient domain of solutions and keep the equations
small. Poonen \cite{Poonen03} used a choice of prime
denominators to obtain undecidability in a subring of
\(\Q\). We first work in full rings of integers.
Checcoli and Fehm \cite{CF143} studied how splitting
controls Northcott's finiteness property. Our construction
forces splitting at each fixed prime after a computable
stage. A new ramified prime at each step gives an independent
effective height bound.

Let \(L\) be the computable totally real field of
Theorem~\ref{th:procyclic143}, whose finite subfields are
cyclic of odd squarefree degree. For \(J\subseteq L\) write
\(\mathcal D(J)\) for the primes \(p\) such that \(J\)
contains a field of degree \(p\) over \(\Q\).
For \(p>5\) let \(a_p\) be the least prime factor of
\((5^p-1)/4\). The tests in \eqref{eq:five143} are
\(p_0(b+mZ)=1\) and its two cubic and two quartic versions.
A truth-table reduction specifies all its queries before
seeing any answers and then uses a total Boolean rule.

\begin{restated}{th:degreeprofile143}
For every subfield \(J\subseteq L\), the following decision
sets are truth-table equivalent to \(\mathcal D(J)\),
uniformly in \(J\).
\begin{enumerate}
\item The primes \(m\) for which \(p_0(5+mZ)=1\)
has a solution over \(\mathcal O_J\).
\item For any one of the five tests in \eqref{eq:five143},
the soluble pairs \(m,b\) over \(\mathcal O_J\).
\end{enumerate}
In the direction from degree primes to equations, there is
a single computable query for each prime \(p>5\), namely
\(m=a_p,\ b=5\). These answers determine \(J\) among
all subfields of \(L\).
\end{restated}

For example, five has order three at 31. In the cubic
subfield of conductor 499 the unit constructed below has
a power with residue five. Figure~\ref{fig:pro143} explains
how this kind of calculation can test an unknown degree.
The actual construction uses degrees greater than five.
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=large,row sep=large]
 p\in\mathcal D(J)\arrow[r,"\text{unique layer}"] &
 K_p\subseteq J\arrow[d,"\text{unit at }a_p"]\\
 p\mid [K:\Q]\arrow[u,"\text{cyclicity}"] &
 5+a_p Z\in\mathcal O_K^\times\arrow[l,"\text{norm}"']
\end{tikzcd}
\caption{The layer \(K_p\) supplies the unit. Conversely a
solution is defined over some finite \(K\subseteq J\), where
the norm forces divisibility of the degree.}
\label{fig:pro143}
\end{figure}
The reverse computation, from finitely many degree queries
to a unit test for arbitrary \(m,b\), needs simultaneous
control at all prime powers in \(m\). It occupies the first
section after this introduction.

\section[Units in a cyclic field]{Scalar unit residues in a cyclic field of prime degree}
\label{sec:cyclounits143}

We shall use an infinite totally real extension in which
every finite subfield is cyclic of odd squarefree degree.
The elementary step is a field ramified at just one large
prime \(r\). An input prime \(m\) splits completely in this
field. We can still force units to have a prescribed residue
modulo \(m\). For the converse algorithm we need to know
which residues occur simultaneously at several prime powers.

For a number field \(K\), denote by \(U_K(m)\) the image
of \(\mathcal O_K^\times\) in
\((\mathcal O_K/m\mathcal O_K)^\times\). We regard the
rational residues \((\Z/m\Z)^\times\) as a subgroup.
For a finite abelian group, the \(p\)-part of an element
is its projection to the \(p\)-primary subgroup. Such a
projection can always be obtained by raising to a power,
so it preserves membership in subgroups.

\begin{lemma}\label{lem:conduct143}
Let \(p\) be an odd prime, and let \(B\) be a finite set
of rational primes. There are arbitrarily large primes \(r\)
satisfying all the following conditions.
\begin{enumerate}
\item \(r\equiv1+p\bmod p^2\).
\item Every \(\ell\in B\) is a \(p\)-th power modulo \(r\).
\item For each \(\ell\in B\) with \(p\mid\ell-1\), one can
prescribe \(r\bmod\ell\) to be any chosen generator of
\(\F_\ell^\times\).
\end{enumerate}
The primes can be found by search.
\end{lemma}
\begin{proof}
Let \(D=\Q(\zeta_p)\) and
\(M=D(\ell^{1/p}:\ell\in B)\), using positive radicals.
The extension \(M/\Q\) is Galois. Its group over \(D\)
is abelian of exponent dividing \(p\) by the action on
the radicals. Complex conjugation acts by inversion on
that group. Since \(p\) is odd, the commutators with
complex conjugation already give the whole group over \(D\).
Every abelian subextension of \(M/\Q\) is therefore in \(D\).
The cyclotomic field of conductor
\(p^2\prod_{\ell\in B,\ p\mid\ell-1}\ell\) intersects
\(M\) exactly in \(D\). The prescribed automorphism on
the cyclotomic field fixes \(D\), so it can be combined
with the identity on \(M\). Chebotarev~\cite{LO126}
gives the result, including when \(p\in B\).
\end{proof}

For such an \(r\) let \(K\) be the unique subfield of degree
\(p\) in \(\Q(\zeta_r)\). It is totally real, cyclic, totally
ramified at \(r\), and unramified elsewhere. Every prime
in \(B\) splits completely, by the cyclotomic Frobenius
description. Put
\[
           \beta=N_{\Q(\zeta_r)/K}(1-\zeta_r).
\]
Then \(N_{K/\Q}\beta=r\). Its principal ideal is the
unique prime above \(r\), so \(r/\beta^p\) is a unit.
In particular if \(m\in B\) is prime and \(p\mid m-1\),
\begin{equation}\label{eq:splitunit143}
 (\tfrac r{\beta^p})^{(m-1)/p}
       \equiv r^{(m-1)/p}\pmod{m\mathcal O_K}.
\end{equation}
Indeed every coordinate of \(\beta\) in the split residue
ring is nonzero. The residue on the right has order \(p\).
This constructs all rational residues of order \(p\)
at that prime.

\begin{theorem}\label{th:scalar143}
Let \(K,p,r,B\) be as in Lemma~\ref{lem:conduct143}
and the definition following it. Let \(m\ge2\) have all
its prime factors in \(B\). Write \(r_p\) for the
\(p\)-part of \(r\bmod m\), and put
\[
                 w=\max_{\ell^a\parallel m}
                                 v_p(\varphi(\ell^a)).
\]
If \(w>0\), the rational \(p\)-primary residues in
\(U_K(m)\) form precisely the group of order \(p\)
\[
                       \langle r_p^{\,p^{w-1}}\rangle .
\]
If \(w=0\), this subgroup is trivial. For every prime
\(q\ne p\) the rational \(q\)-primary unit residues agree
with those from \(\Z^\times\).
\end{theorem}
\begin{proof}
The last statement follows by the norm. A rational
\(q\)-primary residue \(b\) represented by a unit has
\(b^p\equiv\pm1\bmod m\). The \(p\)-th power map is
invertible on this primary group, so \(b\) itself comes
from a sign. Assume \(w>0\).

For each \(\ell^a\parallel m\) put
\(v=v_p(\varphi(\ell^a))\), omitting components with
\(v=0\). The \(p\)-primary part of \((\Z/\ell^a\Z)^\times\)
is cyclic of order \(p^v\) generated by the \(p\)-part
of \(r\). For \(\ell\ne p\) this follows by reduction
modulo \(\ell\), since the kernel has \(\ell\)-power order.
For \(\ell=p\) it follows from \(r\equiv1+p\bmod p^2\)
and \(v_p(r^{p^b}-1)=1+b\) by binomial expansion.
The latter case is needed even for a field completely
split at \(p\).

Let \(\sigma\) generate \(\operatorname{Gal}(K/\Q)\).
At each component order the \(p\) split factors cyclically.
In the primary group of each factor use additive exponents
to the chosen generator. Let \(A_\ell\) be the matrix whose
columns are these vectors of exponents for
\(\beta,\sigma\beta,\ldots,\sigma^{p-1}\beta\). The
columns are cyclic translates of one vector, and all row
and column sums equal one modulo \(p^v\), since the product
of all conjugates is \(r\). Thus \(A_\ell\) is invertible.
Indeed modulo \(p\) it is multiplication by a polynomial
with value one at one in
\(\F_p[X]/((X-1)^p)\), after ordering the factors suitably.
Its determinant is therefore a unit modulo \(p^v\).

Consider the \(p-1\) units \(\sigma^j\beta/\beta\)
for \(1\le j<p\). Their exponent vectors at a component
with \(v=w\), reduced modulo \(p\), are the images of
the independent vectors \(\mathbf e_j-\mathbf e_0\).
They are consequently independent in the global unit
group modulo \(p\)-th powers. By Dirichlet's unit theorem
\cite{Cheb51} the rank is \(p-1\) and the torsion consists
of the signs. The same units thus generate modulo
\(p^w\)-th powers, by an invertible determinant in a
basis modulo torsion. This step permits us to test all
units using just these ratios.

A rational primary residue \(b\) has local exponent
\(b_\ell\) repeated in all \(p\) factors. The calculation
just made says that \(b\) is represented exactly when
there is a vector \(z\in(\Z/p^w\Z)^p\) of sum zero with
\[
             A_\ell z=b_\ell\mathbf 1\bmod p^v
                                \quad\text{for every }\ell .
\]
In this assertion one may project a representing product
of units to its primary part by a common power to remove
the other primary components. As
\(A_\ell^{-1}\mathbf1=\mathbf1\), a component with
\(v=w\) forces \(z=t\mathbf 1\) with \(pt=0\bmod p^w\).
All other components require just \(b_\ell=t\bmod p^v\).
These are precisely the powers of \(r_p^{p^{w-1}}\).
\end{proof}

\begin{example}\label{ex:scalar143}
Take \(p=3\) and \(m=7\cdot13\cdot19\). The three
exponents \(v\) are \(1,1,2\). The first two components
of every rational primary unit residue must therefore be
one. At 19 they can be any cube root of unity, for instance
\(7\), since \(7^3\equiv1\bmod19\). For the smaller modulus
\(7\cdot13\) both exponents are one, so the two components
vary together in a single group of order three. They cannot
be chosen independently even though each prime splits
completely. At modulus \(9\) alone the unit residues of
three-power order are \(1,4,7\) when three is included
in \(B\).
\end{example}

When using this calculation in an algorithm, there is no
need to know a future \(r\). Fix for each \(\ell\ne p\)
with \(p\mid\ell-1\) the least positive primitive root
modulo \(\ell\), and use it in Lemma~\ref{lem:conduct143}.
For \(\ell\ne p\) the \(p\)-part lifts uniquely from
\(\ell\) to \(\ell^a\), since the reduction kernel has
order prime to \(p\). At \(p^a\), if \(v=a-1=w>0\),
then \(r^{p^{w-1}}\equiv1+p^{a-1}\bmod p^a\).
If \(0<v<w\) its component is one. Thus the group
in Theorem~\ref{th:scalar143} is independent of all
remaining choices of \(r\).

\begin{example}
At \(p=3,\ r=499,\ m=31\) we have \(r\equiv4\bmod9\)
and \(31^{166}\equiv1\bmod499\).
Thus \(31\) splits in the cubic layer. As
\(499\equiv3\bmod31\), formula~\eqref{eq:splitunit143}
gives
\[
          (499/\beta^3)^{20}\equiv3^{20}
                              \equiv5\bmod 31\mathcal O_K .
\]
Here \(3^{10}\equiv25\) and \(25^2\equiv5\bmod31\).
This computation is also checked in the full cyclotomic
ring by the accompanying program.
\end{example}

\section[One procyclic field]{One procyclic field and its computable subfields}
\label{sec:splitfields143}

The input will be a prime \(m\) and the residue will usually
be five. An odd prime \(q\) in the order of five modulo \(m\)
will occur in the degree of a finite subfield only when a
specified computation accepts. For the construction of the field
we require all prime divisors of this order to be fresh, and
each of them to occur just once. We also require all input
primes to split completely throughout the field.

\begin{lemma}\label{lem:squarefree143}
Let \(R\ge5\) be an integer, \(b\le R\) a prime equal to one
modulo four, and \(q>R\) prime. There are arbitrarily large
primes \(m\) such that
\begin{enumerate}
\item \(m\equiv-1\bmod4\) and \(m\equiv-1\bmod s\) for
every odd prime \(s\le R\),
\item \(m-1\) is squarefree and \(q\mid m-1\),
\item \(b\) is not a \(q\)-th power modulo \(m\), while
every prime \(s\le R\) other than \(b\) is such a power.
\end{enumerate}
In particular \(d=\operatorname{ord}_m(b)\) is odd and
squarefree, \(q\mid d\), and each prime divisor of \(d\)
exceeds \(R\).
\end{lemma}
\begin{proof}
Over \(D=\Q(\zeta_q)\) adjoin \(q\)-th roots of all primes
through \(R\) and a \(q\)-th root of \(\zeta_q\). The classes
of these radicands are independent modulo \(q\)-th powers.
Valuations at the unramified primes in the list force each
rational exponent to vanish modulo \(q\). The remaining
assertion follows from \([D(\zeta_{q^2}):D]=q\).
The independent actions on the radicals all occur. Indeed
a proper subgroup of the exponent space over \(\F_q\)
would admit a nonzero annihilator and thus give a product
of radicals in \(D\), contrary to independence.

Prescribe identity on the radicals of the primes other than
\(b\), and nonidentity on the two remaining radicals.
The first congruences can be imposed simultaneously.
Their cyclotomic field has conductor prime to \(q\) and
degree prime to \(q\), so after base change to \(D\) it is
disjoint from this extension of \(q\)-power degree.
The indicated conjugacy class gives positive prime density
\(\delta\) by Chebotarev~\cite{LO126}, with
\(v_q(m-1)=1\). The whole field used is unramified outside
\(q\) and the primes through \(R\).

At any fixed finite set of further primes \(l>R,\ l\ne q\),
exclude \(m\equiv1\bmod l^2\). The new cyclotomic field is
disjoint from the previous field, since the intersection
would be unramified at all finite primes and hence trivial
by Minkowski's discriminant bound. The density is therefore
multiplied by the product of \(1-1/\varphi(l^2)\) over
these \(l\). These products have a positive lower bound.
For the remaining primes \(Y<l\le X^{1/4}\) the
Brun--Titchmarsh inequality~\cite{BT107} gives a total
upper bound
\[
         \ll \frac{X}{\log X}\sum_{l>Y}\frac{1}{l(l-1)}
\]
for the excluded primes \(m\le X\). The larger \(l\)
contribute \(O(X^{3/4})\), by counting multiples of \(l^2\)
up to \(X\). First fix \(Y\) large enough, then let \(X\)
grow. This proves the assertion on squarefreeness.
Finally \(b\) is a quadratic residue by reciprocity, so its
order is odd. The other claims on the order follow from
the congruences and the nontrivial \(q\)-th power class.
All the tests are elementary finite calculations.
\end{proof}

We give the scheduling in detail. Fix an effective enumeration
\((W_h)_{h\ge0}\) of the computably enumerable subsets of
\(\mathbb N\), and a computable, nondecreasing, unbounded
function \(g\colon\mathbb N\to\mathbb Z_{\ge1}\).
We use indices \(i\ge1\) for all quadruples
\((h,e,j,\delta)\) with \(h,e,j\in\mathbb N,\ \delta=0,1\),
with \(i\ge j\). Reserve also infinitely many indices for
unconditional steps. This can be done by a pairing function
and reserving every other index. An ordinary index is accepted
if \(e\in W_h\). An unconditional index is always accepted.

\paragraph{Input primes.}
At stage \(n\ge1\) first choose \(b_n=5\) for column
\(\delta=0\) and for unconditional indices. In column one
take a prime \(b_n\equiv1\bmod4\) larger than \(5,n\)
and all previously selected primes. Take \(R_n\) at least
\(n,5,b_n\) and all prime choices at preceding stages, and
choose \(q_n>R_n\) prime. Use Lemma~\ref{lem:squarefree143}
to find \(m_n>q_n+2\) and put \(d_n=\operatorname{ord}_{m_n} b_n\).
Thus the \(d_n\) are pairwise coprime odd squarefree numbers,
all greater than one.

For use with denominators also choose a prime \(s_n\) exceeding
all these choices, \(2^{n^2}\) and a threshold at which
\(g\) reaches \(n\), with
\[
                      s_n\equiv1\bmod\prod_{i\le n}m_i .
\]
Use Dirichlet's theorem. Write \(\Sigma=\{s_n:n\ge1\}\).
Every member is a \(q_i\)-th power modulo \(m_i\), including
the earlier ones by Lemma~\ref{lem:squarefree143}.

\paragraph{Finite table at stage \(n\).}
Put \(D_n=\prod_{i\le n} d_i\). Take strictly increasing
integers \(H_n\ge n\) with \(g(H_n)\ge D_n\).
For every \(i\le n\) and prime \(p\mid d_i\), prepare
a candidate cyclic field \(K_{i,n,p}\) of degree \(p\).
Take \(B\) in Lemma~\ref{lem:conduct143} to contain all
primes through \(H_n\), all \(m_j\) for \(j\le n\), and
the following extra prime for each requested \(p\).
Let \(a_p\) be the least prime divisor of
\[
                            (5^p-1)/4 .
\]
It is odd and the order of five modulo \(a_p\) is exactly
\(p\), since a prime giving order one would divide four.
These extra primes may be included in the next bound \(R_{n+1}\).
Use the least primitive roots as specified after
Example~\ref{ex:scalar143}. Take the new conductor prime
\(r=r_{i,n,p}\) larger than all prime choices so far,
larger than every member of \(B\), and satisfying
\[
                    r>(2n^2)^{n^2D_n^2}.
\]
In forming the table, take the conductors in strictly
increasing order. For the \(u\)-th candidate over all tables
also require \(r>2^{u^2}\) and \(g(r)\ge u\).
No stage needs to know which indices will be accepted.
In particular the entire table is computable before
consulting any enumeration of the \(W_h\).

\paragraph{Adjoining fields.}
Use a fixed dovetailing of the enumerations. At stage \(n\)
take every \(i\le n\) for which acceptance is now known
and no earlier table was used for \(i\). Adjoin precisely
the fields \(K_{i,n,p}\), \(p\mid d_i\), for each such
\(i\). Never act again for this \(i\).
Let \(L\) be the union, and let \(L_h\) retain just the
unconditional steps and those with first coordinate \(h\).
These are increasing unions of explicitly given finite
fields. All selected factors have distinct prime degrees.
In particular \(D_n\) bounds the degree at the end of
stage \(n\), even though there were many more candidates.

\begin{theorem}\label{th:procyclic143}
The field \(L\) and each \(L_h\) are infinite totally real
Galois extensions of \(\Q\), all of whose finite subfields
are cyclic of odd squarefree degree. Every input prime
\(m_i\) splits completely. The local degree at a rational
prime \(l\) is at most \(g(l)\), and the completion is
already obtained at a computable finite stage. The sets of
ramified primes are recursive and the ramification is tame.
For each of these sets and for \(\Sigma\), denoted here by
\(S\), one has
\[
       \#\{s\in S:s\le X\}\le g(\lfloor X\rfloor),\qquad
             \sum_{s\in S}s^{-\epsilon}<\infty\quad(\epsilon>0).
\]
For every number field \(F\), the fields \(FL\) and \(FL_h\)
are decidable in an effective algebraic closure of \(\Q\)
and have effective Northcott, uniformly in \(F,h\).
Their rings of integers are decidable as well.
\end{theorem}
\begin{proof}
The distinct prime degrees give disjoint cyclic factors
by coprimality of each new degree with the preceding product.
Every finite subfield is contained in a finite cyclic layer.
This also proves that the infinite Galois group is procyclic,
as one can choose a generator in every factor simultaneously.
The unconditional steps ensure infinitude.

A layer of conductor \(r\) from a stage before \(i\) splits
at \(m_i\) because \(m_i\equiv-1\bmod r\) and the layer is
real. All later layers split there by construction. For a
prime \(l\), find the first \(n\) with \(H_n\ge l\). Every
factor from this stage onwards splits at \(l\). For \(n=1\)
the local degree is one. Otherwise it is at most
\(D_{n-1}\le g(H_{n-1})\le g(l)\). This gives an effective
local description by the finite compositum through stage
\(n-1\). Ramification occurs precisely at retained conductors.
Each conductor is new and totally ramified of prime degree
different from its residue characteristic, and all other
factors are unramified there. The size conditions on the
candidates and on \(s_n\) give the two bounds and allow
membership to be tested up to any given integer. In
particular the procedure uses only stages already simulated,
even for an index accepted very late.

For the height assertion let \(f=[F:\Q]\). At every sufficiently
large stage \(n\ge f\), all new conductors exceed
\(|\operatorname{disc} F|\). On adjoining each selected factor
separately, the previous field including \(F\) is unramified
at its conductor \(r\). Total ramification of degree \(p\)
persists under that unramified base change. The larger
field has degree at most \(fD_n\).
If \(\alpha\) is new at this step and is nonintegral at
a place above \(r\), then its absolute multiplicative height
is at least \(r^{1/(fD_n)}\). Otherwise take a distinct
conjugate \(\alpha'\) over the preceding field. At a chosen
place over \(r\) the two residues coincide by total
ramification. The nonzero difference gives
\[
        r^{1/(fD_n)^2}\le H((\alpha-\alpha')^{-1})
                                 \le 2H(\alpha)^2 .
\]
Here even the compositum of the two conjugate fields has
degree at most \((fD_n)^2\). Hence \(H(\alpha)>n\).
The cutoff is computable from \(F\) and a rational height
bound. Before the cutoff, enumerate algebraic numbers in the
finite layer by their primitive minimal polynomials. In degree
\(a\) and height at most \(B\ge1\) all coefficients have
absolute value at most \(2^a B^a\) by the Mahler measure
formula. Root membership and height comparisons are finite
algebraic calculations. This gives the requested list, and
a height bound for an individual algebraic number decides
its membership. The minimal polynomial also tests integrality.
\end{proof}

\begin{example}
For \(p=3\) the extra test prime is \(a_3=31\), since
\((125-1)/4=31\). This illustrates the extra test even
though the table starts with larger degrees. At a candidate
with \(p=7\) one has
\((5^7-1)/4=19531\). The role of this extra test is to read
one cyclic factor at a time, whereas the main prime \(m_i\)
can test an entire product of degrees.
\end{example}

\section[Degree primes and equations]{Reading the degrees of all subfields from one equation}
\label{sec:unitdegrees143}

For any subfield \(J\subseteq L\), put
\[
        \mathcal D(J)=\{p\text{ prime}:J\text{ contains a
                                field of degree }p\}.
\]
A selected prime degree occurs in exactly one cyclic factor.
Since all finite composita have squarefree cyclic degree,
\(J\) is the compositum of the factors for \(p\in\mathcal D(J)\).
This applies without any computability assumption on \(J\).
We shall recover this set from unit congruences and prove
a converse that does not require an effective search for the
stage at which a given degree is selected.

For clarity, our five tests have coefficients \(m\ge1,\ b\in\Z\).
They ask for a point on the conic and the following pairs
of cubics and quartics, with \(\delta=0,1\) and \(U\)
omitted when \(\delta=0\):
\begin{equation}\label{eq:five143}
 \begin{aligned}
      p_0(b+mZ)&=1,\\
      p_0(b+m(Z(1+Y)+\delta U^2))&=1,\\
      (p_0(b+mZ)-1)^2&=m^2p_0(p_0^3-x^3+\delta p_0 U^2).
 \end{aligned}
\end{equation}
The subscript on \(p_0\) distinguishes the coordinate
from a prime. A conic point lifts with \(Y=U=0\)
or \(x=p_0,\ U=0\), as applicable. Each cubic point
gives a conic point immediately. In the quartics reduction
modulo \(p_0\) shows that \(p_0\) is a unit. Over an
integrally closed domain of characteristic zero,
\((p_0(b+mZ)-1)/m\) has square in the domain and hence
belongs to it. Thus \(Z'=(p_0^{-1}-b)/m\) supplies
a conic point. All five problems agree over the full
rings of integers and their localisations.

\begin{theorem}\label{th:degreeprofile143}
For every subfield \(J\subseteq L\), the following decision
sets are truth-table equivalent to \(\mathcal D(J)\),
uniformly in \(J\).
\begin{enumerate}
\item The primes \(m\) for which \(p_0(5+mZ)=1\)
has a solution over \(\mathcal O_J\).
\item For any one of the five tests in \eqref{eq:five143},
the soluble pairs \(m,b\) over \(\mathcal O_J\).
\end{enumerate}
In the direction from degree primes to equations, there is
a single computable query for each prime \(p>5\), namely
\(m=a_p,\ b=5\). These answers determine \(J\) among
all subfields of \(L\).
\end{theorem}
\begin{proof}
If \(p\in\mathcal D(J)\), the unique layer of degree \(p\)
splits at \(a_p\) and its conductor is primitive modulo
\(a_p\). Equation~\eqref{eq:splitunit143} and a suitable
power give a unit congruent to five there, since five has
order \(p\). Conversely, take a solution over a finite
subfield of degree \(d\). Taking the norm of \(5+a_pZ\)
gives \(5^d\equiv\pm1\bmod a_p\). Its odd order forces
\(p\mid d\), which yields the required subfield. Primes
at most five never occur in our degrees.

For the other direction we give an explicit list of oracle
queries and a total procedure on the possible answers.
At \(m=1\) the answer is always yes. Otherwise first require
\((m,b)=1\). A solution is equivalent to a unit congruent
to \(b\) modulo \(m\). Factor \(\varphi(m)\) and write
\(b\) modulo \(m\) as the product of its primary parts.
Each part is an integral power of \(b\) in this finite group,
so the tests on the parts are equivalent together to the
original test. Ask in parallel which primes \(p\mid\varphi(m)\)
belong to \(\mathcal D(J)\).

For the \(p\)-part, if the answer is negative, the only
possible residues are those from signs. Indeed the norm
of a unit over a field of degree prime to \(p\) gives a
sign and one can invert the degree on the primary group.
If the answer is positive, the only field needed is the
unique selected factor \(K_p\) of degree \(p\). To see
this, enlarge a finite field of definition of a solution
inside \(J\) by \(K_p\), and take the norm to \(K_p\).
The relative degree is prime to \(p\), by squarefreeness.
Raising the resulting unit to an inverse exponent modulo
the order of the residue recovers it over \(K_p\).

Simulate only the first \(m\) stages of the construction
of \(L\). If \(K_p\) has actually been adjoined by then, the test in
that finite field is effective. For instance enumerate
units until logarithmic independence of a full-rank list
is certified by approximating a nonzero regulator minor,
dovetailing the approximations. Dirichlet's theorem ensures
termination. By subtracting integer combinations of the
logarithmic vectors, every unit has a representative with
bounded archimedean logarithms in all embeddings.
Rounding an upper bound outwards and enumerating the
resulting bounded lattice points in \(\mathcal O_{K_p}\)
gives a finite generating set together with the initial
list. Compute its image in the finite residue ring.

If \(K_p\) has not yet been adjoined, every possible later
choice has all prime divisors of \(m\) in its splitting
set and the same prescribed generators at them. Apply
Theorem~\ref{th:scalar143} with the rule following
Example~\ref{ex:scalar143}. This test uses only \(m,p\)
and the fixed choices of primitive roots. In particular
a positive oracle answer does not start an unbounded
search for the field. Impossible answers at \(p\le5\)
may simply be replaced by negative ones. All branches
are total, as required for a truth-table reduction.
\end{proof}

\begin{example}
For an odd prime degree \(p\) occurring in \(L\),
let \(b=5\) and \(m=a_p\). If \(J\) is the compositum
of all the other factors, every finite subfield of \(J\)
has degree prime to \(p\). Thus the conic has no integral
point over \(J\). Adjoining that one factor supplies
a unit and hence a point. If two subfields differ even
in one factor, this gives a prime distinguishing them.
\end{example}

\begin{corollary}\label{cor:onefield143}
The five problems over \(\mathcal O_{L_h}\), including
their restrictions to prime \(m\) and \(b=5\), have
the truth-table degree of \(W_h\), uniformly in \(h\).
This holds in one ambient decidable procyclic field \(L\).
For any fixed \(c\ge1\) the same truth-table degree holds
for the conic and both cubics over \(\Z+c\mathcal O_{L_h}\).
\end{corollary}
\begin{proof}
For a candidate \(p\), the list of \(d_i\) with \(i<p\)
suffices, since each prime divisor of \(d_i\) exceeds \(i\).
If \(p\) occurs it does so just once. Its membership
in \(\mathcal D(L_h)\) is then decided by the type of
the index and at most one query to \(W_h\). Conversely
the ordinary index with data \((h,e,1,0)\) gives
\(q_i\in\mathcal D(L_h)\) exactly for \(e\in W_h\).

For the order \(\Z+c\mathcal O_{L_h}\), a conic solution
is equivalent to a unit of \(\mathcal O_{L_h}\) congruent
to \(b+ma\bmod mc\) for some integer \(0\le a<c\).
Indeed write \(Z=a+cz\) in one direction. In the other,
the inverse of the unit reduces to an integer modulo \(c\),
since \(b+ma\) is prime to \(c\). Thus one has a finite
union of full-ring tests, with all queries specified in
advance. The reverse reduction for this order follows
from the next theorem with \(F=\Q,\ T=\varnothing\).
\end{proof}

\begin{theorem}\label{th:robust143}
Fix any number field \(F\), positive integer \(c\), finite
set \(T\) of rational primes and index \(h\). Let \(A\)
be any ring satisfying
\[
     \Z+c\mathcal O_{L_h}\ \subseteq A\subseteq\
                  \mathcal O_{FL_h}[(\Sigma\cup T)^{-1}] .
\]
Given \(e\), take the ordinary index \(i\) for
\((h,e,j,\delta_0)\), with \(j\ge\max(\{c,[F:\Q]\}\cup T)\).
Use column \(\delta_0=1\), or either column if \(5\notin T\).
For \(m=m_i,\ b=b_i\), each of the five equations has
an \(A\)-point exactly when \(e\in W_h\). For the conic,
the two cubics and the four-variable quartic this is
equivalent to Zariski density. All these inputs have
rational points and \(\Z_l\)-points for every prime \(l\),
and none has an ordinary integer point. All the hypersurfaces
are smooth and geometrically integral over \(\Q\).
\end{theorem}
\begin{proof}
If \(e\in W_h\), take the product of the selected layers
for index \(i\), that is, their compositum of degree \(d_i\).
For each \(p\mid d_i\) apply \eqref{eq:splitunit143}
at \(m_i\). Powers of the resulting units give every
residue of order \(p\). Multiplication gives a unit
\(\alpha\equiv b_i\bmod m_i\), since the order of \(b_i\)
is the squarefree number \(d_i\).
All primes dividing \(c\) split in these layers because
\(c\le j\le i\) and their stage \(n\) has \(H_n\ge n\ge i\).
Consequently \(\alpha^{\varphi(c)}\equiv1\bmod c\).
The prime divisors of \(d_i\) exceed \(c\), hence one may
raise \(\alpha\) to an exponent divisible by \(\varphi(c)\)
and congruent to one modulo \(d_i\). We now have
\(\alpha\equiv1\bmod c\) as well.
Since \(m_i>c\), both \(\alpha^{-1}\) and
\((\alpha-b_i)/m_i\) lie in the lower ring, proving
sufficiency, including all the lifts.

Conversely, a solution in the upper ring gives a conic
solution there. Its coordinates lie in the corresponding
localisation for \(FK\), with \(K\) a finite layer in \(L_h\).
The norm of \(b_i+m_iZ\) is a rational unit supported on
\(\Sigma\cup T\), congruent to \(b_i^{[FK:\Q]}\bmod m_i\).
This reduction is valid since \(m_i\notin\Sigma\cup T\).
All inverted primes and the sign are \(q_i\)-th powers
at \(m_i\). For \(T\) this uses \(\max T\le j\) when
\(T\ne\varnothing\) and \(b_i\notin T\).
But \(b_i\) is not a \(q_i\)-th power there.
Thus \(q_i\mid[FK:\Q]\), and \(q_i>[F:\Q]\) forces
\(q_i\mid[K:\Q]\). Only acceptance of \(i\) can supply
this prime, so \(e\in W_h\).

For density, take an infinite-order unit \(\epsilon\) in
the finite layer of degree \(d_i\) and replace it by a
positive power congruent to one modulo \(cm_i\).
Use the infinitely many units \(\alpha\epsilon^n\)
in the conic. For the cubics choose \(1+Y\) independently
among powers of \(\epsilon\), and \(U\) integral when
present. Then solve for \(Z\) on the open set \(1+Y\ne0\).
For the four-variable quartic put
\[
 t=1+2ak,\quad v-u=a,\quad v+u=(1-t^3)/a,\qquad
              a\in2\Z\setminus\{0\},\quad k\in\Z .
\]
These are integers and \(v^2-u^2=1-t^3\).
For independent conic points \((p_0,Z_0)\) take
\(x=p_0t,\ U=p_0u,\ Z=Z_0+p_0v\).
The pairs \((a,t)\) are dense in their affine plane,
by varying \(k\) at each \(a\). The formulas use
independent coordinates on \(v-u\ne0\), giving density.
We have not used density on the genus-one curve
\(v^2=1-t^3\).

Finally \((b_i,m_i)=1\) and \(b_i\not\equiv\pm1\bmod m_i\).
Thus neither sign gives an ordinary integral solution.
Use \(p_0=1/b_i,\ Z=0\) away from the prime divisors of
\(b_i\) and \(p_0=1,\ Z=(1-b_i)/m_i\) at them.
Over characteristic zero the conic and cubics are principal
opens of affine spaces by eliminating \(p_0\). In the
quartics put \(t=x/p_0,\ u=U/p_0,\ v=(p_0(b_i+m_iZ)-1)/(m_i p_0^2)\).
One obtains the product of a torus with \(v^2=1-t^3+\delta u^2\).
Smoothness and geometric integrality follow from the simple
roots of \(1-t^3\), or from \((v-u)(v+u)=1-t^3\)
in the four-variable case.
\end{proof}

\begin{corollary}\label{cor:finite143}
For every fixed number field \(F\), the five problems
on arbitrary \(m,b\) over \(\mathcal O_{FL_h}\) have
truth-table degree that of \(W_h\). The upper reduction
is asserted separately for each \(F,h\).
\end{corollary}
\begin{proof}
For a prime \(p\nmid[F:\Q]\), a rational \(p\)-primary
unit residue over \(FL_h\) already occurs over \(L_h\).
Indeed the finite extension \(FL_h/L_h\) has degree
\([F:F\cap L_h]\), since \(L_h/\Q\) is Galois.
The norm and the inverse exponent give descent. The norm
respects the congruence by taking the product over
embeddings. For \(\alpha\equiv b\bmod m\) we obtain
\(N(\alpha)\equiv b^{[FL_h:L_h]}\bmod m\mathcal O_{L_h}\).
For the finitely many \(p\mid[F:\Q]\) it suffices to
hard-code the corresponding degree-\(p\) factors of \(L_h\)
when present, or their absence. Over \(F\) composed with
that factor, all remaining relative degrees are prime
to \(p\), because every other factor is Galois of prime
degree different from \(p\). Use norm descent again and
the finite unit algorithm. This proves the upper reduction.
The lower one is Theorem~\ref{th:robust143} with \(c=1\)
and no additional primes.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}